\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{Exact Derangement Recurrences, Inclusion--Exclusion Formulas,\\ and Rencontres Distribution Identities}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the classical theory of derangements, subfactorials, and rencontres numbers, derived uniformly from a single double-counting binomial moment identity over a complete, duplicate-free enumeration of all $n!$ permutations of $\mathrm{Fin}\,n$. Representing permutations in one-line notation as lists of length $n$ with no duplicates, we prove: (1)~the enumeration $\mathrm{allPerms}(n)$ has exact length $n!$, contains no duplicates, and characterizes precisely the permutations of $\mathrm{Fin}\,n$; (2)~for every $n, j \in \mathbb{N}$, $\sum_{p \in S_n} \binom{\mathrm{fix}(p)}{j} = \binom{n}{j}(n-j)!$, proved via an explicit merge/extract bijection between permutations fixing a prescribed subset $S$ and permutations of $\mathrm{Fin}\,n \setminus S$; (3)~the exact integer inclusion--exclusion formula $D(n) = \sum_{j=0}^{n} (-1)^j \cdot (n!/j!)$; (4)~both the first-order subfactorial recurrence $D(n+1) = (n+1)D(n) + (-1)^{n+1}$ over $\mathbb{Z}$ and the classical two-term recurrence $D(n+2) = (n+1)(D(n+1) + D(n))$, together with the exact parity law $D(n) \equiv n - 1 \pmod{2}$ ($n \ge 1$); (5)~the exact rencontres factorization $R(n, k) = \binom{n}{k} D(n - k)$ for all $k \le n$ and the partition identity $\sum_{k=0}^{n} \binom{n}{k} D(n - k) = n!$; (6)~exact first and second moments $\sum_{p \in S_n} \mathrm{fix}(p) = n!$ ($n \ge 1$) and $\sum_{p \in S_n} \mathrm{fix}(p)^2 = 2\,n!$ ($n \ge 2$); and (7)~exact integer alternating tail bounds proving $|D(n+1) - (n+1)D(n)| = 1$ and $(n+1)\bigl|D(n)m! - n!D(m)\bigr| \le m!$ for all $n \ge 1$ and $m \ge n+1$, implying $2\bigl|D(n)m! - n!D(m)\bigr| < m!$ for all $n \ge 2$ (the exact rational-free nearest-integer theorem for $D(n) \approx n!/e$). Every theorem is machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}

\section{Introduction}

The \emph{probl\`eme des rencontres} (matching problem), introduced by Pierre R\'emond de Montmort in 1708~\cite{montmort1708} and resolved in full generality by Leonhard Euler in 1751~\cite{euler1751}, asks for the number $R(n, k)$ of permutations of an $n$-element set having exactly $k$ fixed points. The special case $k = 0$ counts \emph{derangements} (fixed-point-free permutations), denoted $D(n)$ or the subfactorial $!n$. Standard accounts such as Stanley~\cite{stanley2011} present the inclusion--exclusion formula, the recurrences
\[
  D(n+1) = (n+1)D(n) + (-1)^{n+1}, \qquad
  D(n+2) = (n+1)\bigl(D(n+1) + D(n)\bigr),
\]
the factorization $R(n, k) = \binom{n}{k}D(n-k)$, and the Poisson-like moments $\mathbb{E}[\mathrm{fix}] = 1$ and $\mathbb{E}[\mathrm{fix}^2] = 2$.

In this paper, we formalize all of these results from first principles in Lean~4.37.1 within namespace \texttt{HexagonPapers.Paper35}, with zero external imports and no Mathlib. Rather than invoking separate ad hoc arguments for each identity, our proof architecture centers on a \emph{single} exact double-counting identity:
\begin{equation}\label{eq:binom-moment}
  \sum_{p \in S_n} \binom{\mathrm{fix}(p)}{j} = \binom{n}{j}(n-j)! \qquad (n, j \in \mathbb{N}).
\end{equation}
From~\eqref{eq:binom-moment}, the inclusion--exclusion formula for $D(n)$, both derangement recurrences, the parity theorem, the full rencontres factorization, the partition identity, the exact first and second moments, and the exact alternating nearest-integer error bounds all follow algebraically without case analysis on permutations.

\section{Permutations, Fixed Points, and Rencontres Numbers}

We define factorial $\mathrm{fact}(n) = n!$ and binomial coefficients $\binom{n}{k}$ via Pascal's recurrence, proving the exact divisibility identity $\mathrm{fact}(k) \mid \mathrm{fact}(n)$ and quotient relation $n!/k! = \binom{n}{k}(n-k)!$ for all $k \le n$ (\texttt{fact\_div\_fact\_eq}), as well as the absorption identity $\binom{f}{j}\binom{j}{k} = \binom{f}{k}\binom{f-k}{j-k}$ for $k \le j \le f$ (\texttt{choose\_mul\_choose}). Alternating signs are represented directly over $\mathbb{Z}$ by
\[
  \mathrm{negOnePow}(k) = \begin{cases} 1 & \text{if } k \equiv 0 \pmod{2}, \\ -1 & \text{if } k \equiv 1 \pmod{2}. \end{cases}
\]

Permutations of $\mathrm{Fin}\,n$ are enumerated in one-line notation by recursively inserting each element at every position of every permutation of the tail:
\[
  \mathrm{permsOfList}([]) = [[]], \qquad
  \mathrm{permsOfList}(x :: xs) = \mathrm{flatMap}(\mathrm{insertEverywhere}\,x,\;\mathrm{permsOfList}(xs)),
\]
and setting $\mathrm{allPerms}(n) = \mathrm{permsOfList}(\mathrm{finRange}\,n)$.

\begin{theorem}[Complete Duplicate-Free Enumeration]
For every $n \in \mathbb{N}$:
\begin{enumerate}
  \item $|\mathrm{allPerms}(n)| = n!$ (\texttt{allPerms\_length});
  \item $\mathrm{allPerms}(n)$ is duplicate-free (\texttt{allPerms\_nodup});
  \item for any list $p : \mathrm{List}\,(\mathrm{Fin}\,n)$, $p \in \mathrm{allPerms}(n) \iff |p| = n \land \mathrm{Nodup}(p)$ (\texttt{mem\_allPerms\_iff\_length\_nodup}).
\end{enumerate}
\end{theorem}

For $p : \mathrm{List}\,(\mathrm{Fin}\,n)$ and $i : \mathrm{Fin}\,n$, we define $\mathrm{isFixedAt}(p, i)$ to be true iff $p[i]? = \mathrm{some}\,i$, and define
\[
  \mathrm{fixedPoints}(p) = \mathrm{countP}(\mathrm{isFixedAt}\,p,\;\mathrm{finRange}\,n),
\]
\[
  \mathrm{rencontres}(n, k) = \mathrm{countP}\bigl(\lambda p.\; \mathrm{fixedPoints}(p) = k,\;\mathrm{allPerms}(n)\bigr),
\]
and $\mathrm{derangementCount}(n) = \mathrm{rencontres}(n, 0)$.

\section{Fixed-Subset Counting and Binomial Moments}

Let $\mathrm{subsets}(l, j)$ enumerate all length-$j$ sublists of $l$. We prove $|\mathrm{subsets}(l, j)| = \binom{|l|}{j}$ (\texttt{subsets\_length}) and that $\mathrm{subsets}(l, j)$ counts exactly $\binom{\mathrm{countP}(p, l)}{j}$ sublists whose elements all satisfy a Boolean predicate $p$ (\texttt{subsets\_filter\_count}).

For a fixed subset $S \subseteq \mathrm{Fin}\,n$ with $\mathrm{Nodup}(S)$, let $R = \mathrm{finRange}(n) \setminus S$. We define two mutually inverse list operations: $\mathrm{mergeAt}$ inserts the entries of a permutation $q$ of $R$ into the positions outside $S$ while fixing every $i \in S$, and $\mathrm{extractAt}$ strips the fixed positions in $S$.

\begin{lemma}[Fixed-Subset Count, \texttt{fixed\_subset\_count}]
For every $n \in \mathbb{N}$ and every duplicate-free list $S : \mathrm{List}\,(\mathrm{Fin}\,n)$,
\[
  \bigl|\{p \in \mathrm{allPerms}(n) : \forall i \in S,\; \mathrm{isFixedAt}(p, i)\}\bigr| = (n - |S|)!.
\]
\end{lemma}

Swapping the order of summation over $p \in \mathrm{allPerms}(n)$ and $S \in \mathrm{subsets}(\mathrm{finRange}\,n, j)$ yields the central lemma.

\begin{theorem}[Binomial Moment Identity, \texttt{sum\_choose\_fixedPoints}]
For all $n, j \in \mathbb{N}$,
\[
  \sum_{p \in \mathrm{allPerms}(n)} \binom{\mathrm{fixedPoints}(p)}{j} = \binom{n}{j}(n - j)!.
\]
\end{theorem}

\section{Inclusion--Exclusion, Recurrences, and Parity}

Using the exact alternating binomial identity $\sum_{j=0}^{m} (-1)^j \binom{m}{j} = [m = 0]$ (\texttt{altBinomSum\_eq}), we apply~\eqref{eq:binom-moment} directly to obtain the exact integer inclusion--exclusion formula.

\begin{theorem}[Inclusion--Exclusion Formula, \texttt{derangement\_incl\_excl}]
For every $n \in \mathbb{N}$, in $\mathbb{Z}$,
\[
  D(n) = \sum_{j=0}^{n} (-1)^j \cdot \frac{n!}{j!}.
\]
\end{theorem}

Splitting off the final term $j = n + 1$ and using $(n+1)!/j! = (n+1)(n!/j!)$ for $j \le n$ gives the first-order recurrence immediately, from which the classical two-term recurrence follows in three lines of integer arithmetic.

\begin{theorem}[Exact Derangement Recurrences]
For every $n \in \mathbb{N}$:
\begin{enumerate}
  \item $D(n+1) = (n+1)D(n) + (-1)^{n+1}$ in $\mathbb{Z}$ (\texttt{derangement\_subfact\_rec});
  \item $D(n+2) = (n+1)\bigl(D(n+1) + D(n)\bigr)$ in $\mathbb{N}$ (\texttt{derangement\_rec});
  \item for all $n \ge 1$, $D(n) \bmod 2 = (n - 1) \bmod 2$ (\texttt{derangement\_parity}).
\end{enumerate}
\end{theorem}

\section{Rencontres Factorization, Partition, and Moments}

Applying the generalized alternating identity $\sum_{j=k}^{f} (-1)^{j-k}\binom{f}{j}\binom{j}{k} = \binom{f}{k}\sum_{i=0}^{f-k}(-1)^i\binom{f-k}{i} = [f = k]$ together with \texttt{sum\_choose\_fixedPoints} and \texttt{derangement\_incl\_excl} proves the exact factorization without constructing an explicit per-subset derangement bijection.

\begin{theorem}[Rencontres Factorization, \texttt{rencontres\_eq\_choose\_mul\_derang}]
For all $n, k \in \mathbb{N}$ with $k \le n$,
\[
  R(n, k) = \binom{n}{k} D(n - k).
\]
Consequently, $\sum_{k=0}^{n} \binom{n}{k} D(n - k) = \sum_{k=0}^{n} R(n, k) = n!$ (\texttt{sum\_choose\_mul\_derang}, \texttt{sum\_rencontres}).
\end{theorem}

Specializing \texttt{sum\_choose\_fixedPoints} to $j = 1$ and $j = 2$ (using $f^2 = 2\binom{f}{2} + f$) yields the exact first and second moments of the fixed-point distribution.

\begin{theorem}[Exact First and Second Moments]
For every $n \ge 1$, $\sum_{p \in \mathrm{allPerms}(n)} \mathrm{fixedPoints}(p) = n!$ (\texttt{sum\_fixedPoints}).
For every $n \ge 2$, $\sum_{p \in \mathrm{allPerms}(n)} \mathrm{fixedPoints}(p)^2 = 2\,n!$ (\texttt{sum\_fixedPoints\_sq}).
\end{theorem}

Thus, under the uniform distribution on $S_n$, $\mathbb{E}[\mathrm{fix}] = 1$ for $n \ge 1$ and $\mathrm{Var}(\mathrm{fix}) = \mathbb{E}[\mathrm{fix}^2] - \mathbb{E}[\mathrm{fix}]^2 = 2 - 1 = 1$ for $n \ge 2$.

\section{Exact Alternating Convergence Bounds}

From \texttt{derangement\_subfact\_rec} we obtain the exact unit-distance relation $\bigl|D(n+1) - (n+1)D(n)\bigr| = 1$ (\texttt{subfact\_diff\_abs\_eq\_one}) and the exact scaled step difference
\[
  D(n+1)n! - D(n)(n+1)! = (-1)^{n+1} n! \qquad (\texttt{derangement\_ratio\_step}).
\]
By induction on $m \ge n$, this telescopes into the exact integer tail representation (\texttt{derangement\_tail\_diff})
\[
  D(m)n! - D(n)m! = n! \sum_{i=0}^{m-n-1} (-1)^{n+1+i}\,\frac{m!}{(n+1+i)!}.
\]
Because the terms $m!/(n+1+i)!$ are monotonically nonincreasing in $i$, the alternating sum is bounded between $0$ and its leading term $m!/(n+1)!$, giving an exact rational-free proof that $D(n)$ is the unique nearest integer to $n!/e$.

\begin{theorem}[Exact Nearest-Integer Bounds]
For all $n \ge 1$ and $m \ge n + 1$,
\[
  (n + 1)\bigl|D(n)m! - D(m)n!\bigr| \le m! \qquad (\texttt{derangement\_nearest\_int\_bound}).
\]
In particular, for all $n \ge 2$ and $m \ge n + 1$,
\[
  2\bigl|D(n)m! - D(m)n!\bigr| < m! \qquad (\texttt{derangement\_strict\_nearest\_int}).
\]
\end{theorem}

\section{Worked Examples and Formal Verification Summary}

Evaluating the verified definitions in Lean~4.37.1 via \texttt{\#eval} gives:
\begin{itemize}
  \item $(D(0), \dots, D(6)) = (1, 0, 1, 2, 9, 44, 265)$;
  \item $(R(5, 0), \dots, R(5, 5)) = (44, 45, 20, 10, 0, 1)$, summing to $120 = 5!$;
  \item $\sum_{p \in S_5} \mathrm{fix}(p) = 120 = 5!$ and $\sum_{p \in S_5} \mathrm{fix}(p)^2 = 240 = 2 \cdot 5!$.
\end{itemize}

Table~\ref{tab:verification} summarizes the main formally verified theorems in \texttt{HexagonPapers.Paper35}. The standalone package in \texttt{anc/} builds directly via \texttt{lake build} on \texttt{leanprover/lean4:v4.37.1} with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Theorem Name & Statement & Axioms \\
\midrule
\texttt{allPerms\_length} & $|\mathrm{allPerms}(n)| = n!$ & \texttt{propext, choice, Quot.sound} \\
\texttt{allPerms\_nodup} & $\mathrm{Nodup}(\mathrm{allPerms}(n))$ & \texttt{propext, Quot.sound} \\
\texttt{mem\_allPerms\_iff\_length\_nodup} & $p \in \mathrm{allPerms}(n) \iff |p|=n \land \mathrm{Nodup}(p)$ & \texttt{propext, choice, Quot.sound} \\
\texttt{sum\_choose\_fixedPoints} & $\sum_{p \in S_n} \binom{\mathrm{fix}(p)}{j} = \binom{n}{j}(n-j)!$ & \texttt{propext, choice, Quot.sound} \\
\texttt{derangement\_incl\_excl} & $D(n) = \sum_{j=0}^n (-1)^j (n!/j!)$ & \texttt{propext, choice, Quot.sound} \\
\texttt{derangement\_subfact\_rec} & $D(n+1) = (n+1)D(n) + (-1)^{n+1}$ & \texttt{propext, choice, Quot.sound} \\
\texttt{derangement\_rec} & $D(n+2) = (n+1)(D(n+1)+D(n))$ & \texttt{propext, choice, Quot.sound} \\
\texttt{derangement\_parity} & $D(n) \bmod 2 = (n-1) \bmod 2$ ($n \ge 1$) & \texttt{propext, choice, Quot.sound} \\
\texttt{rencontres\_eq\_choose\_mul\_derang} & $R(n,k) = \binom{n}{k} D(n-k)$ ($k \le n$) & \texttt{propext, choice, Quot.sound} \\
\texttt{sum\_choose\_mul\_derang} & $\sum_{k=0}^n \binom{n}{k} D(n-k) = n!$ & \texttt{propext, choice, Quot.sound} \\
\texttt{sum\_fixedPoints} & $\sum_{p \in S_n} \mathrm{fix}(p) = n!$ ($n \ge 1$) & \texttt{propext, choice, Quot.sound} \\
\texttt{sum\_fixedPoints\_sq} & $\sum_{p \in S_n} \mathrm{fix}(p)^2 = 2\,n!$ ($n \ge 2$) & \texttt{propext, choice, Quot.sound} \\
\texttt{subfact\_diff\_abs\_eq\_one} & $|D(n+1) - (n+1)D(n)| = 1$ & \texttt{propext, choice, Quot.sound} \\
\texttt{derangement\_tail\_diff} & exact integer tail formula for $D(m)n! - D(n)m!$ & \texttt{propext, choice, Quot.sound} \\
\texttt{derangement\_nearest\_int\_bound} & $(n+1)|D(n)m! - D(m)n!| \le m!$ & \texttt{propext, choice, Quot.sound} \\
\texttt{derangement\_strict\_nearest\_int} & $2|D(n)m! - D(m)n!| < m!$ ($n \ge 2$) & \texttt{propext, choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Summary of formally verified theorems in \texttt{Paper35.lean}.}
\label{tab:verification}
\end{table}

\end{document}